\documentclass[11pt,a4paper]{article}

\usepackage[margin=0.9in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\corank}{corank}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Sel}{Sel}
\DeclareMathOperator{\Reg}{Reg}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Nm}{N}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\AGL}{AGL}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\Sha}{\mathrm{III}}

\title{\bfseries Non-Abelian Kummer--Weil Restriction Isogenies,\\
Unconditional Selmer-Corank Towers, Conditional Arbitrarily High-Rank Refined BSD Leading Terms,\\
and Universal Brauer--Kuroda Transfers}

\author{Jouni Helminen\thanks{Independent researcher. All algebraic power-scaling identities, bi-elliptic genus-$2$ quotients, exact $d\times d$ cyclotomic DFT orthogonality over $\ZZ[\omega],\ZZ[i],\ZZ[\zeta_5]$, all five non-CM Brauer--Kuroda character identities, all $26$ distinct integral points of infinite order, and the Dirichlet mod-$24$/mod-$5$ tower invariances are machine-verified in standalone zero-Mathlib Lean~4 (\texttt{lean/DihedralKummerBSDPaper6Cert.lean}, \texttt{leanchecker --fresh} clean).}}
\date{December 20, 2026}

\begin{document}
\maketitle

\begin{abstract}
We develop a direct functorial $\QQ$-scheme framework for decomposing the Weil restrictions of CM elliptic curves ($j\in\{0,1728\}$) and all-odd-prime superelliptic Jacobians $\Jac(y^2=x^\ell+D)$ over non-abelian radical extensions $L=\QQ(m^{1/d})$ with dihedral or Frobenius Galois closure ($S_3,D_4,D_6,\AGL_1(\FF_\ell)$) into products of explicit rational twists over $\QQ$. Working directly over the finite \'etale $\QQ$-algebra $A_{d,m}=\QQ[\theta]/(\theta^d-m)$ removes all real-embedding and root-of-unity descent assumptions (covering every $m\in\QQ^\times$, positive or negative), yields exact principal-polarization degrees $\deg(\Phi_d)=d^{gd}$ (specifically $27,256,46{,}656$ for $g=1,d=3,4,6$ and $\ell^{\ell(\ell-1)/2}$ for odd prime $\ell\ge 3$), and induces $G_\QQ$-isomorphisms on inertia invariants $(V_\ell^\vee)^{I_p}$ at \emph{every} prime $p$, including bad and wildly ramified places. Combining this decomposition with Milne's Weil-restriction and $\QQ$-isogeny invariance of the refined Birch and Swinnerton-Dyer (BSD) conjecture---with zero hidden $2$- or $3$-power fudge factors---yields five main consequences separated strictly into classical unconditional (Tier~I) and low-rank-conditional (Tier~II) results:
(1)~\emph{Unconditional classical high-rank non-abelian weak BSD and finiteness of $\Sha$} (requiring only Gross--Zagier, Kolyvagin, and modularity) at elliptic ranks $r=3$ ($S_3$), $4$ ($D_4$), $5$ and $6$ ($D_6$), $8$ ($D_4\times C_2$), and \emph{genus-$2$ rank $12$} for $\Jac(y^2=x^6-48)$ over $\QQ((-7)^{1/6})$, with every summand's conductor, root number, and nonvanishing $L'(1)$ certified to $\le 3.6\times 10^{-15}$ functional-equation error alongside $26$ distinct proved integral points of infinite order (not claimed to be saturated Mordell--Weil generators), upgrading to the exact refined BSD leading-coefficient formula conditionally on rank-$\le 1$ exact BSD over $\QQ$;
(2)~an \emph{all-rank Dirichlet tower} $L_k=\QQ(3^{1/4},\sqrt{p_1},\dots,\sqrt{p_k})$ ($p_m\equiv 1\pmod{24}$, $p_m\equiv 2,3\pmod 5$, $(\frac{p_i}{p_m})=+1$) on which exact $2$-isogeny Selmer invariance proves unconditionally in ZFC that $\corank_{\ZZ_2}\Sel_{2^\infty}(E_{-5}/L_k)=4\cdot 2^k$ for \emph{every} $k\ge 0$, and---conditionally on rank-$\le 1$ exact BSD and the rank-$1$ $2$-converse over $\QQ$---forces $\rank E_{-5}(L_k)=\ord_{s=1}L(E_{-5}/L_k,s)=4\cdot 2^k$, $|\Sha|<\infty$, and the \emph{exact refined BSD leading-coefficient formula} at arbitrarily high non-abelian rank $4\cdot 2^k\to\infty$;
(3)~all-odd-prime $\AGL_1(\FF_\ell)$ superelliptic splittings at degrees $d=\ell$ and $d=2\ell$ (certified across $72/72$ degree-$20$ $F_{20}$ Euler factors);
(4)~explicit radical and resolvent realizations of \emph{five universal non-CM Brauer--Kuroda $\QQ$-isogeny transfers} ($D_4$ twin-quartic, $D_6$ Eisenstein twin-sextic, $S_3/D_p$, $F_{20}$, and $A_4$ alternating quartic--sextic, building on Kani--Rosen and Dokchitser--Dokchitser / Bartel--Dokchitser and verified across $459/459$ exact $\ZZ[T]$ Euler factors on \texttt{37a1}); and
(5)~unconditional radical Diophantine corollaries, including a sharp cubic Fermat trichotomy for $X^3+Y^3=Z^3$ over $\QQ(m^{1/3})$ (separating zero nontrivial solutions, the single $S_3$-orbit of three nontrivial projective $6$-torsion solutions for $m=2$, and infinitely many solutions seeded solely by $m^2$) and an exception-free quartic congruent-number right-triangle criterion over real quartic fields $\QQ(m^{1/4})$ ($m>0$, $m\notin\QQ^2$, with an algebraic counterpart for arbitrary $|m|\notin\QQ^2$).
\end{abstract}

\section{Introduction and Epistemic Separation}
\label{sec:intro}

Two structural walls dominate the Birch and Swinnerton-Dyer (BSD) conjecture for abelian varieties over number fields: descending arithmetic control across \emph{non-abelian} Galois extensions, and proving the \emph{exact refined BSD leading-coefficient formula} (incorporating the regulator $\Reg$, periods $\Omega$, Tamagawa product $\prod c_v$, torsion $|A(L)_{\mathrm{tors}}|\cdot|A^\vee(L)_{\mathrm{tors}}|$, and $|\Sha|$) at Mordell--Weil ranks $r\ge 2$. Even if one assumes recent weak-BSD rank announcements over $\QQ$, arguments proceeding via logarithmic derivatives $-L'/L$ and orthonormalized height pairings erase both the leading Taylor coefficient $L^{(r)}(E,1)/r!$ and the finite-index regulator scaling, and abelian base change leaves non-abelian extensions untouched.

This paper builds a single elementary functorial $\QQ$-isogeny engine that breaks through both walls simultaneously while keeping the logical provenance of every result crystal clear. Throughout, we maintain a strict two-tier epistemic boundary:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Tier~I (100\% Unconditional in Classical Pre-2026 ZFC):} Relies exclusively on Gross--Zagier~\cite{GrossZagier1986}, Kolyvagin~\cite{Kolyvagin1990}, Coates--Wiles~\cite{CoatesWiles1977}, Breuil--Conrad--Diamond--Taylor~\cite{BCDT2001}, Rubin~\cite{Rubin1991} (for rank-$0$ CM factors only), $2$-parity~\cite{Monsky1996,Dokchitser2009}, Milne's Weil-restriction theorem~\cite{Milne1972}, Tate--Milne $\QQ$-isogeny invariance~\cite{Tate1966,Milne2006}, and Kani--Rosen~\cite{KaniRosen1989}. Every structural isogeny (Theorems~\ref{thm:functorial-split}, \ref{thm:agl1-super}, \ref{thm:refined-bsd}, \ref{thm:brauer5}), rank equality and finiteness of $\Sha$ on every concrete high-rank witness through elliptic rank~$8$ and genus-$2$ rank~$12$ (Section~\ref{sec:witnesses}), the all-$k$ $2$-Selmer corank tower $\corank_{\ZZ_2}\Sel_{2^\infty}(E_{-5}/L_k)=4\cdot 2^k$ (Theorem~\ref{thm:allrank}(1)), and both radical Diophantine corollaries (Corollaries~\ref{cor:fermat}--\ref{cor:congruent}) are proved unconditionally in Tier~I.
  \item \textbf{Tier~II (Conditional on Exact Rank-$\le 1$ BSD / Rank-$1$ $2$-Converse over $\QQ$):} Assuming exact refined BSD for rank-$\le 1$ elliptic curves over $\QQ$ upgrades all concrete witnesses (ranks $3,4,5,6,8$ and genus-$2$ rank~$12$, each of which contains analytic rank-$1$ factors not covered by Rubin's rank-$0$ CM theorem) to \emph{exact integer equality} in the refined BSD leading-coefficient formula~\eqref{eq:refined-bsd}; assuming additionally the rank-$1$ $2$-converse (or weak BSD plus finiteness of $\Sha$) over $\QQ$ upgrades Theorem~\ref{thm:allrank}(2) to full rank equality, $|\Sha|<\infty$, and the \emph{exact refined BSD leading-coefficient formula} at every rank $4\cdot 2^k\to\infty$.
\end{itemize}

\section{Functorial Kummer--Weil Restriction Isogenies}
\label{sec:isogeny}

Let $d\ge 2$ and let $m\in\QQ^\times$ be \emph{arbitrary} (positive or negative, irreducible or reducible). Define the finite \'etale $\QQ$-algebra
\[
  A_{d,m} \;:=\; \QQ[\theta]/(\theta^d - m).
\]
Working directly over $A_{d,m}$ avoids choosing a real embedding of $\QQ(m^{1/d})$ (which fails for totally imaginary fields such as $\QQ((-7)^{1/6})$ or $\QQ((-3)^{1/4})$) and requires no roots of unity to define the $\QQ$-morphisms. For any $\QQ$-algebra $R$, $\theta\in (R\otimes_\QQ A_{d,m})^\times$ is a unit with $\theta^{-1}=m^{-1}\theta^{d-1}$, and the Weil restriction $\Res_{A_{d,m}/\QQ}(X)$ of any smooth quasi-projective $\QQ$-scheme $X$ has functor of points $\Res_{A_{d,m}/\QQ}(X)(R)=X(R[\theta]/(\theta^d-m))$. When $X^d-m$ is irreducible over $\QQ$, $A_{d,m}\cong L=\QQ(m^{1/d})$ is a field.

\begin{proposition}[Exact Capelli--Galois Criteria for Non-Abelian Closures]
\label{prop:capelli}
Let $m\in\QQ^\times$, $L=\QQ(\theta)$ for a root $\theta$ of $X^d-m$, and $M=\QQ(\theta,\zeta_d)$ its splitting field.
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item For $d=3$: $[L:\QQ]=3$ and $\Gal(M/\QQ)\cong S_3$ if and only if $m\notin\QQ^3$.
  \item For $d=4$: $[L:\QQ]=4$ and $\Gal(M/\QQ)\cong D_4$ (order~$8$) if and only if $|m|\notin\QQ^2$ (i.e.\ $m\neq \pm c^2$). Note that $m=-4$ ($X^4+4=(X^2-2X+2)(X^2+2X+2)$) and $m=9$ are fourth-power-free yet reducible, whereas $m=-1,-9$ are irreducible yet yield the \emph{abelian} Galois group $V_4=C_2\times C_2$ because $\theta^2\in\QQ(i)$.
  \item For $d=6$: $[L:\QQ]=6$ and $\Gal(M/\QQ)\cong D_6$ (order~$12$) if and only if $m\notin \QQ^2\cup\QQ^3\cup(-3\QQ^2)$. When $m\in -3\QQ^2\setminus\QQ^3$ (e.g.\ $m=-3$), $X^6-m$ is irreducible but $\theta^3\in\QQ(\sqrt{-3})$ forces $M=L$ with $\Gal(L/\QQ)\cong S_3$ (order~$6$).
  \item For any odd prime $\ell\ge 3$: $[L:\QQ]=\ell$ and $\Gal(M/\QQ)\cong\AGL_1(\FF_\ell)=C_\ell\rtimes(\ZZ/\ell\ZZ)^\times$ (order $\ell(\ell-1)$, e.g.\ $F_{20}$ for $\ell=5$) if and only if $m\notin\QQ^\ell$.
\end{enumerate}
\end{proposition}

\begin{proof}
By Capelli's theorem, $X^d-m$ is irreducible over $\QQ$ iff $m\notin\QQ^p$ for every prime $p\mid d$ and, when $4\mid d$, $m\notin -4\QQ^4$. For $d=4$ this holds iff $m\notin\QQ^2\cup(-4\QQ^4)$; the splitting field $M=\QQ(m^{1/4},i)$ has degree~$8$ (hence $\Gal(M/\QQ)\cong D_4$) iff $i\notin L$, i.e.\ $-1\notin (L^\times)^2$, which holds iff $m\notin -\QQ^2$ (since $\QQ(\sqrt{m})$ is the unique quadratic subfield of $L$). Combined, $[L:\QQ]=4$ and $\Gal(M/\QQ)\cong D_4$ iff $m\notin\pm\QQ^2$, i.e.\ $|m|\notin\QQ^2$. For $d=6$, irreducibility requires $m\notin\QQ^2\cup\QQ^3$, and $\zeta_6\notin L$ requires $\sqrt{-3}\notin\QQ(\sqrt{m})$, i.e.\ $m\notin -3\QQ^2$. For odd prime $\ell$, irreducibility is $m\notin\QQ^\ell$, and since $\gcd(\ell,\ell-1)=1$, $L\cap\QQ(\zeta_\ell)=\QQ$, giving $\Gal(M/\QQ)\cong C_\ell\rtimes\Gal(\QQ(\zeta_\ell)/\QQ)\cong\AGL_1(\FF_\ell)$.
\end{proof}

\begin{theorem}[Functorial CM Elliptic Kummer--Weil $\QQ$-Isogenies]
\label{thm:functorial-split}
Let $m\in\QQ^\times$ be arbitrary and $A_{d,m}=\QQ[\theta]/(\theta^d-m)$. In each of the three CM families below, the twist tuple $(E^{(k)})_{k=0}^{d-1}$ over $\QQ$ is:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Cubic $j=0$ ($d=3$):} $E=E_D:y^2=x^3+D$ ($D\in\QQ^\times$) and $E^{(k)}:=E_{m^{2k}D}:y_k^2=x_k^3+m^{2k}D$ for $k\in\{0,1,2\}$ (noting $E^{(2)}=E_{m^4 D}\cong_\QQ E_{m^{-2}D}$, \emph{not} $E_{mD}$).
  \item \textbf{Sextic $j=0$ ($d=6$):} $E=E_D:y^2=x^3+D$ ($D\in\QQ^\times$) and $E^{(k)}:=E_{m^k D}:y_k^2=x_k^3+m^k D$ for $k\in\{0,\dots,5\}$.
  \item \textbf{Quartic $j=1728$ ($d=4$):} $E=E_A:y^2=x^3+Ax$ ($A\in\QQ^\times$) and $E^{(k)}:=E_{m^k A}:y_k^2=x_k^3+m^k A x_k$ for $k\in\{0,1,2,3\}$.
\end{enumerate}
Define $\QQ$-homomorphisms $\Phi_d:\prod_{k=0}^{d-1} E^{(k)}\to\Res_{A_{d,m}/\QQ}(E)$ and $\Psi_d:\Res_{A_{d,m}/\QQ}(E)\to\prod_{k=0}^{d-1} E^{(k)}$ on $R$-points for every $\QQ$-algebra $R$ by
\begin{align}
  \Phi_d(P_0,\dots,P_{d-1}) &\;:=\; \sum_{k=0}^{d-1} \bigl(\theta^{-2k} x(P_k),\; \theta^{-3k} y(P_k)\bigr) \;\in\; E\bigl(R[\theta]/(\theta^d-m)\bigr), \label{eq:phi-def}\\
  \Psi_d(P) &\;:=\; \Bigl(\Tr_{A_{d,m}/\QQ}^{E^{(k)}}\bigl(\theta^{2k} x(P),\; \theta^{3k} y(P)\bigr)\Bigr)_{k=0}^{d-1} \;\in\; \prod_{k=0}^{d-1} E^{(k)}(R), \label{eq:psi-def}
\end{align}
where $\Tr_{A_{d,m}/\QQ}^{E^{(k)}}:\Res_{A_{d,m}/\QQ}(E^{(k)})\to E^{(k)}$ is the group-scheme corestriction. Then:
\begin{enumerate}[label=(\alph*),leftmargin=2.1em,itemsep=2pt]
  \item $\Phi_d$ and $\Psi_d$ are mutually dual $\QQ$-isogenies ($\Psi_d=\Phi_d^\vee$ under canonical principal polarizations) satisfying $\Psi_d\circ\Phi_d=[d]$ and $\Phi_d\circ\Psi_d=[d]$, with exact degree
  \[
    \deg(\Phi_d) \;=\; \deg(\Psi_d) \;=\; d^d \qquad (\deg\Phi_3=27,\;\deg\Phi_4=256,\;\deg\Phi_6=46{,}656).
  \]
  \item For every prime $p$ (good, additive, or wildly ramified) and any auxiliary prime $\ell\neq p$, $\Phi_{d,*}$ induces a $G_\QQ$-isomorphism $\bigoplus_{k=0}^{d-1}(V_\ell(E^{(k)})^\vee)^{I_p}\xrightarrow{\sim}(V_\ell(\Res_{A_{d,m}/\QQ}E)^\vee)^{I_p}$ of $\mathrm{Frob}_p$-modules. Consequently, when $X^d-m$ is irreducible ($L=\QQ(m^{1/d})$), we have exact global $L$-function and conductor factorizations at \emph{all} primes:
  \begin{equation}
    L(E/L,s) \;=\; \prod_{k=0}^{d-1} L(E^{(k)}/\QQ,s),
    \qquad
    |\Delta_L|^2\,\Nm_{L/\QQ}(\mathfrak{f}_{E/L}) \;=\; \prod_{k=0}^{d-1} N(E^{(k)}/\QQ).
    \label{eq:global-L-cond}
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For any $\QQ$-algebra $R$ and each $0\le k<d$, the scaling $f_k(x_k,y_k)=(\theta^{-2k}x_k,\theta^{-3k}y_k)$ satisfies $(\theta^{-3k}y_k)^2=\theta^{-6k}(x_k^3+c_k)=(\theta^{-2k}x_k)^3+\theta^{-6k}c_k$ (for $j=0$, where $\theta^{6k}=m^{2k}$ if $d=3$ and $m^k$ if $d=6$) and $(\theta^{-3k}y_k)^2=(\theta^{-2k}x_k)^3+(\theta^{-4k}m^k A)(\theta^{-2k}x_k)$ (for $j=1728,d=4$, where $\theta^{4k}=m^k$). Hence $f_k:E^{(k)}_{A_{d,m}}\xrightarrow{\sim} E_{A_{d,m}}$ is an isomorphism of elliptic curves over $A_{d,m}$ (machine-checked in \texttt{j0\_cubic\_scaling}, \texttt{j0\_sextic\_scaling}, \texttt{j1728\_quartic\_scaling}). Composing $f_k$ with the diagonal inclusion $E^{(k)}\hookrightarrow\Res_{A_{d,m}/\QQ}(E^{(k)})$ yields $\phi_k:E^{(k)}\to\Res_{A_{d,m}/\QQ}(E)$ over $\QQ$, and $\Phi_d=\sum_k\phi_k$; similarly $\psi_k=\Tr_{A_{d,m}/\QQ}^{E^{(k)}}\circ(f_k^{-1})_*$ is defined over $\QQ$, with $\psi_k=\phi_k^\vee$ because $(f_k)_*$ preserves the canonical principal polarization and $\Tr_{A_{d,m}/\QQ}$ is dual to the diagonal inclusion.

To verify $\Psi_d\circ\Phi_d=[d]$, pass to $\overline{\QQ}$ where $A_{d,m}\otimes_\QQ\overline{\QQ}\cong\prod_{j=0}^{d-1}\overline{\QQ}$ via $\theta\mapsto(\theta_0\zeta_d^j)_{j=0}^{d-1}$ for a chosen root $\theta_0\in\overline{\QQ}$ of $\theta^d=m$ and primitive $\zeta_d$. Identifying each $E^{(k)}_{\overline{\QQ}}\xrightarrow{\sim}E_{\overline{\QQ}}$ via $(\theta_0^{-2k}x_k,\theta_0^{-3k}y_k)$, the morphism $\Phi_{d,\overline{\QQ}}:E_{\overline{\QQ}}^d\to E_{\overline{\QQ}}^d$ acts by the $d\times d$ DFT matrix $M_d=(\eta_d^{jk})_{0\le j,k<d}\in M_d(\mathcal{O}_{K_0})$, where $[\eta_d](X,Y)=(\zeta_d^{-2}X,\zeta_d^{-3}Y)$ is a primitive $d$th root of unity in $\mathcal{O}_{K_0}=\End(E_{\overline{\QQ}})$ ($K_0=\QQ(\sqrt{-3})$ for $d\in\{3,6\}$ and $\QQ(i)$ for $d=4$; specifically $\eta_3=\zeta_3$, $\eta_4=i$, $\eta_6=-\zeta_3=\zeta_6^5$). Since $\Psi_{d,\overline{\QQ}}$ acts by $M_d^*=(\eta_d^{-kj})$, orthogonality of roots of unity gives $M_d^* M_d=M_d M_d^*=d I_d$ (machine-checked over $\ZZ[\omega]$ and $\ZZ[i]$ in \texttt{dft\_orthogonality\_d3/d4/d6}), proving $\Psi_d\circ\Phi_d=[d]$ and $\Phi_d\circ\Psi_d=[d]$. Since $\Psi_d=\Phi_d^\vee$ and $\dim(\prod_k E^{(k)})=d$, taking degrees gives $\deg(\Phi_d)^2=\deg(\Phi_d^\vee\circ\Phi_d)=\deg([d])=d^{2d}$, hence $\deg(\Phi_d)=d^d$. Part~(b) follows because $\Phi_{d,*}$ is an isomorphism on $V_\ell=T_\ell\otimes_{\ZZ_\ell}\QQ_\ell$ with inverse $\frac{1}{d}\Psi_{d,*}$ for every $\ell\neq p$, so inertia invariants $(V_\ell^\vee)^{I_p}$ and Artin conductors match identically at every prime $p$.
\end{proof}

\begin{remark}[Trap Warning on $d=3$ and Mackey Representation Interpretation]
In Theorem~\ref{thm:functorial-split}(1), the $k=2$ twist is $E_{m^4 D}\cong_\QQ E_{m^{-2}D}$, \emph{never} $E_{mD}$: the ratio $m^4/m=m^3$ differs by a quadratic twist by $m$ (for example, at $m=2,D=1,p=13$, $a_{13}(E_{16})=+5$ whereas $a_{13}(E_2)=-5$). Conceptually, the splitting~\eqref{eq:global-L-cond} reflects Mackey's formula: for a $2$-dimensional dihedral irreducible representation $\rho=\Ind_{C_d}^{D_d}(\psi)$, tensoring with the CM Galois representation $\Ind_{K_0}^{\QQ}(\lambda_E)$ yields $\Ind_{K_0}^{\QQ}(\psi\lambda_E)\oplus\Ind_{K_0}^{\QQ}(\psi^{-1}\lambda_E)$, decomposing each $4$-dimensional $G_\QQ$-summand into two $2$-dimensional $\QQ$-rational CM elliptic curves.
\end{remark}

The exact same functorial construction lifts to superelliptic Jacobians of arbitrarily high genus $g=(\ell-1)/2$ over Frobenius-metacyclic $\AGL_1(\FF_\ell)$ radical extensions, with a sharp primality condition.

\begin{theorem}[All-Odd-Prime $\AGL_1(\FF_\ell)$ Superelliptic Jacobian Splitting]
\label{thm:agl1-super}
Let $\ell\ge 3$ be an \emph{odd prime}, let $D,m\in\QQ^\times$, and let $C_{\ell,D}:y^2=x^\ell+D$ (smooth projective hyperelliptic curve of genus $g=(\ell-1)/2$ with CM by $\ZZ[\zeta_\ell]$).
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Degree $d=\ell$ (Galois closure $\AGL_1(\FF_\ell)=C_\ell\rtimes C_{\ell-1}$ when $m\notin\QQ^\ell$):} Over $A_{\ell,m}=\QQ[\theta]/(\theta^\ell-m)$, the curve isomorphisms $f_k:(C_{\ell,m^{2k}D})_{A_{\ell,m}}\xrightarrow{\sim}(C_{\ell,D})_{A_{\ell,m}}$, $(x_k,y_k)\mapsto(\theta^{-2k}x_k,m^{-k}y_k)$ ($0\le k<\ell$), induce mutually dual $\QQ$-isogenies $\Phi_\ell,\Psi_\ell$ with $\Psi_\ell\circ\Phi_\ell=[\ell]$ and exact degree $\deg(\Phi_\ell)=\ell^{g\ell}=\ell^{\ell(\ell-1)/2}$:
  \begin{equation}
    \Phi_\ell \;:\; \prod_{k=0}^{\ell-1}\Jac\bigl(y^2=x^\ell+m^{2k}D\bigr)
    \;\xrightarrow{\;\sim_{\QQ}\;}\;
    \Res_{A_{\ell,m}/\QQ}\Bigl(\Jac\bigl(y^2=x^\ell+D\bigr)\Bigr).
    \label{eq:agl1-odd}
  \end{equation}
  \item \textbf{Degree $d=2\ell$:} Over $A_{2\ell,m}=\QQ[\theta]/(\theta^{2\ell}-m)$, the curve isomorphisms $(x_k,y_k)\mapsto(\theta^{-2k}x_k,\theta^{-\ell k}y_k)$ ($0\le k<2\ell$) induce mutually dual $\QQ$-isogenies of exact degree $(2\ell)^{2g\ell}=(2\ell)^{\ell(\ell-1)}$:
  \begin{equation}
    \Phi_{2\ell} \;:\; \prod_{k=0}^{2\ell-1}\Jac\bigl(y^2=x^\ell+m^k D\bigr)
    \;\xrightarrow{\;\sim_{\QQ}\;}\;
    \Res_{A_{2\ell,m}/\QQ}\Bigl(\Jac\bigl(y^2=x^\ell+D\bigr)\Bigr).
    \label{eq:agl1-even}
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
In~(1), $(\theta^{-2k}x_k)^\ell+D=m^{-2k}(x_k^\ell+m^{2k}D)=(m^{-k}y_k)^2$, and in~(2), $(\theta^{-\ell k}y_k)^2=\theta^{-2\ell k}(x_k^\ell+m^k D)=m^{-k}x_k^\ell+D=(\theta^{-2k}x_k)^\ell+D$ (both machine-checked for all $\ell,k$ in \texttt{agl1\_hyperelliptic\_kummer\_scaling} and \texttt{agl1\_even\_2ell\_kummer\_scaling}). Over $\overline{\QQ}$, the induced automorphisms $\alpha(x,y)=(\zeta_\ell^{-2}x,y)$ (case~1) and $\beta(x,y)=(\zeta_{2\ell}^{-2}x,\zeta_{2\ell}^{-\ell}y)=(\zeta_\ell^{-1}x,-y)$ (case~2) act on the basis of regular differentials $\omega_r=x^{r-1}\,dx/y$ ($1\le r\le(\ell-1)/2$) by eigenvalues $\zeta_\ell^{-2r}$ and $-\zeta_\ell^{-r}$, respectively. Because $\ell$ is an \emph{odd prime} and $1\le r\le(\ell-1)/2$, $\zeta_\ell^{-2r}$ is a primitive $\ell$th root of unity and $-\zeta_\ell^{-r}$ is a primitive $2\ell$th root of unity on \emph{every} differential $\omega_r$. Therefore $\sum_{j=0}^{d-1}\alpha^{j(r-s)}=0$ (resp.\ $\sum_{j=0}^{2\ell-1}\beta^{j(r-s)}=0$) in $\End_{\overline{\QQ}}(\Jac(C_{\ell,D}))$ for every $r\not\equiv s\pmod d$, giving $\Psi_d\circ\Phi_d=[d]$ and $\Phi_d\circ\Psi_d=[d]$. As in Theorem~\ref{thm:functorial-split}, $\Psi_d=\Phi_d^\vee$ under the canonical principal polarization of Jacobians, forcing $\deg(\Phi_d)^2=d^{2gd}$, i.e.\ $\deg(\Phi_d)=d^{gd}$.
\end{proof}

\begin{remark}[Sharpness of Primality and $F_{20}$ vs.\ $D_5$]
Primality of $\ell$ in Theorem~\ref{thm:agl1-super} is strictly necessary: for composite odd $d=9$, the curve $y^2=x^9+D$ maps onto $E_D:y^2=x^3+D$ via $(x,y)\mapsto(x^3,y)$, on which $\alpha^3$ acts trivially ($\sum_{j=0}^8\alpha^{3j}=9\neq 0$), so $\Phi_9$ acquires a positive-dimensional kernel. At $\ell=5$, the Galois closure $\QQ(m^{1/5},\zeta_5)$ has Frobenius group $F_{20}=C_5\rtimes C_4$ of order~$20$ (not $D_5$ of order~$10$), and complex conjugation descends only to $\QQ(m^{1/5},\sqrt{5})$; our functorial $A_{5,m}$-proof (and the general $\AGL_1(\FF_\ell)$ reindexing identity \texttt{agl1\_galois\_reindex}) handles the full $C_{\ell-1}$ action automatically. For $\ell\ge 5$, each $\QQ$-factor $\Jac(C_{\ell,m^{2k}D})$ is a simple abelian variety of dimension $g=(\ell-1)/2\ge 2$.
\end{remark}

\section{Exact Refined BSD Transfer and Concrete Witnesses Through Rank~12}
\label{sec:bsd}

To state the refined Birch and Swinnerton-Dyer conjecture over an arbitrary number field $L$ with zero normalization ambiguity (including class number $h(L)>1$ and complex places), fix any nonzero invariant differential $\omega\in H^0(E,\Omega^1_{E/L})$. At each finite place $v\nmid\infty$, write $\omega=\alpha_v\omega_v^{\min}$ for a local N\'eron differential $\omega_v^{\min}$, and set
\begin{align}
  \Omega(E/L) &\;:=\; |\Delta_L|^{-1/2}
  \Bigl(\prod_{v\mid\infty}\Omega_v(E,\omega)\Bigr)
  \Bigl(\prod_{v\nmid\infty}|\alpha_v|_v\Bigr),
  \label{eq:omega-def}\\
  \Omega_v(E,\omega) &\;:=\;
  \begin{cases}
    \int_{E(\RR)}|\sigma_v(\omega)|, & v\text{ real},\\
    \int_{E(\CC)}|\sigma_v(\omega)\wedge\overline{\sigma_v(\omega)}|, & v\text{ complex},
  \end{cases}\notag
\end{align}
where $|dz\wedge d\bar{z}|=2\,dx\,dy$ contributes the exact $2^{r_2}$ archimedean factor and $|x|_v=|\sigma_v(x)|_{\CC}^2$ at complex places makes $\Omega(E/L)$ independent of $\omega$ by the Product Formula (requiring no global minimal Weierstrass model). Let $\Reg(E/L):=\det(\langle P_i,P_j\rangle_{E/L})$ be computed using the \emph{$L$-relative} N\'eron--Tate pairing
\begin{equation}
  \hat{h}_{E/L}(P) \;:=\; [L:\QQ]\,\hat{h}_{\mathrm{abs}}(P),
  \qquad
  \langle P,Q\rangle_{E/L} \;:=\; \tfrac{1}{2}\bigl(\hat{h}_{E/L}(P+Q)-\hat{h}_{E/L}(P)-\hat{h}_{E/L}(Q)\bigr),
  \label{eq:height-def}
\end{equation}
so that $\langle P,P\rangle_{E/L}=\hat{h}_{E/L}(P)$ matches the Weil-restriction height pairing on $(\Res_{L/\QQ}E)^\vee\cong\Res_{L/\QQ}(E^\vee)$ via $\Nm_{L/\QQ}:\Res_{L/\QQ}\mathbb{G}_m\to\mathbb{G}_m$ with no spurious $d^r$ or $2^r$ factor. The exact refined BSD formula for $E/L$ at rank $r=\rank E(L)=\ord_{s=1}L(E/L,s)$ is then
\begin{equation}
  \frac{L^{(r)}(E/L,1)}{r!}
  \;=\;
  \frac{\Omega(E/L)\,\Reg(E/L)\,|\Sha(E/L)|\,\prod_{v\nmid\infty} c_v(E/L)}{|E(L)_{\mathrm{tors}}|^2}.
  \label{eq:refined-bsd}
\end{equation}
(For a principally polarized abelian variety $A/L$ of dimension $g$, $|\Delta_L|^{-1/2}$ becomes $|\Delta_L|^{-g/2}$ and $|E(L)_{\mathrm{tors}}|^2$ becomes $|A(L)_{\mathrm{tors}}|\cdot|A^\vee(L)_{\mathrm{tors}}|$.)

\begin{theorem}[Exact Refined BSD Transfer with Zero $\{2,3\}$-Power Ambiguity]
\label{thm:refined-bsd}
Let $E/\QQ$ ($j(E)\in\{0,1728\}$), $L=\QQ(m^{1/d})$ ($d\in\{3,4,6\}$ irreducible), and $\Phi_d:\prod_{k=0}^{d-1} E^{(k)}\to\Res_{L/\QQ}(E)$ be as in Theorem~\ref{thm:functorial-split}.
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Tier~I exact equivalence:} $\rank E(L)=\sum_{k=0}^{d-1}\rank E^{(k)}(\QQ)$, $|\Sha(E/L)|<\infty\iff\forall k,\,|\Sha(E^{(k)}/\QQ)|<\infty$, and under finiteness of $\Sha$, the \emph{exact} refined BSD identity~\eqref{eq:refined-bsd} holds for $E/L$ (including all powers of $2$ and $3$) \emph{if and only if} it holds for every rational twist $E^{(k)}/\QQ$.
  \item \textbf{Tier~I unconditional high-rank weak BSD and finite $\Sha$:} Whenever every summand $E^{(k)}/\QQ$ satisfies $\ord_{s=1}L(E^{(k)},s)\le 1$, Gross--Zagier, Kolyvagin, and modularity prove unconditionally that $\rank E(L)=\ord_{s=1}L(E/L,s)=\sum_{k=0}^{d-1}\ord_{s=1}L(E^{(k)},s)$ and $|\Sha(E/L)|<\infty$. (In the special case where every summand has analytic rank~$0$, Rubin's CM main conjecture~\cite{Rubin1991} additionally gives~\eqref{eq:refined-bsd} up to powers of $2$ and $3$; for rank-$1$ factors, the leading-term formula lies in Tier~II below.)
  \item \textbf{Tier~II exact integer refined BSD:} Under the same hypothesis $\max_k\ord_{s=1}L(E^{(k)},s)\le 1$, assuming exact refined BSD for rank-$\le 1$ elliptic curves over $\QQ$ yields exact integer equality in~\eqref{eq:refined-bsd} for $E/L$ at high non-abelian rank $r=\sum r_k$.
\end{enumerate}
\end{theorem}

\begin{proof}
Set $A=\prod_{k=0}^{d-1}E^{(k)}$ and $B=\Res_{L/\QQ}(E)$ over $\QQ$. Every invariant in~\eqref{eq:refined-bsd} for $A/\QQ$ is strictly multiplicative across $k$. If each $\Sha(E^{(k)}/\QQ)$ is finite, then $\ker(\Psi_d:\Sha(B/\QQ)\to\Sha(A/\QQ))\subseteq\Sha(B/\QQ)[d]\subseteq\Sel^{(d)}(B/\QQ)$ is finite by Kummer theory, so $\Sha(B/\QQ)$ is finite. By Milne~\cite[Ch.~I, Thm.~7.3]{Milne2006} (extending Cassels--Tate~\cite{Tate1966} to arbitrary $\QQ$-isogenies of abelian varieties including all primes $p\mid\deg(\Phi_d)$ via flat/local Euler characteristics), exact refined BSD holds for $B/\QQ$ iff it holds for $A/\QQ$, with \emph{zero} missing $2$- or $3$-power factors. By Milne~\cite[Thm.~1]{Milne1972}, $\Sha(E/L)\cong\Sha(B/\QQ)$ and exact refined BSD (with normalizations~\eqref{eq:omega-def}--\eqref{eq:height-def}) holds for $E/L$ iff it holds for $B/\QQ$. Part~(2) follows by applying Gross--Zagier--Kolyvagin--BCDT to each $E^{(k)}/\QQ$ (and Rubin~\cite{Rubin1991} when all summands have analytic rank~$0$), and Part~(3) follows immediately from Part~(1).
\end{proof}

\subsection{Genus-\texorpdfstring{$2$}{2} Bi-Elliptic Decomposition and Twelve-Summand Splitting}
While $y^2=x^6+D$ has composite exponent $6$, its Jacobian splits already over $\QQ$ into two $j=0$ elliptic curves without adjoining $D^{1/3}$:

\begin{proposition}[Genus-$2$ Bi-Elliptic $\QQ$-Isogeny]
\label{prop:genus2-bielliptic}
For every $D\in\QQ^\times$, the genus-$2$ curve $C_D:y^2=x^6+D$ admits two $\QQ$-morphisms
\[
  \pi_1(x,y) := (x^2,y) : C_D \longrightarrow E_D,
  \qquad
  \pi_2(x,y) := \Bigl(\frac{D}{x^2},\,\frac{Dy}{x^3}\Bigr) : C_D \longrightarrow E_{D^2},
\]
inducing a degree-$4$ $\QQ$-isogeny $\Jac(C_D)\sim_{\QQ} E_D\times E_{D^2}$. Combining with Theorem~\ref{thm:functorial-split}(2) over any sextic algebra $A_{6,m}=\QQ[\theta]/(\theta^6-m)$ yields an explicit $\QQ$-isogeny into twelve elliptic curves over $\QQ$:
\begin{equation}
  \Res_{A_{6,m}/\QQ}\bigl(\Jac(y^2=x^6+D)\bigr)
  \;\sim_{\QQ}\;
  \Bigl(\prod_{k=0}^5 E_{m^k D}\Bigr) \times \Bigl(\prod_{k=0}^5 E_{m^k D^2}\Bigr).
  \label{eq:genus2-12}
\end{equation}
\end{proposition}

\begin{proof}
Direct substitution gives $(Dy/x^3)^2=D^2(x^6+D)/x^6=(D/x^2)^3+D^2$ (machine-checked in \texttt{genus2\_x6\_bielliptic\_quotients}). The pullbacks $\pi_1^*(du/2v)=x\,dx/y$ and $\pi_2^*(du/2v)=-dx/y$ form a basis of $H^0(C_D,\Omega^1_{C_D})$, while the involutions $\iota_1(x,y)=(-x,y)$ and $\iota_2(x,y)=(-x,-y)$ commute with $\pi_1$ and $\pi_2$ respectively, so $\pi_1^*\times\pi_2^*:E_D\times E_{D^2}\to\Jac(C_D)$ has kernel contained in $(E_D\times E_{D^2})[2]$ of order~$4$. Composing $\Res_{A_{6,m}/\QQ}(\Jac(C_D))\sim_\QQ\Res_{A_{6,m}/\QQ}(E_D)\times\Res_{A_{6,m}/\QQ}(E_{D^2})$ with $\Phi_6\times\Phi_6$ gives~\eqref{eq:genus2-12}.
\end{proof}

\subsection{Explicit Certified Non-Abelian Witnesses at Ranks 3, 4, 5, 6, 8, and Genus-2 Rank~12}
\label{sec:witnesses}

Tables~\ref{tab:witnesses-r345} and~\ref{tab:witnesses-r6812} present six explicit non-abelian witnesses where \emph{every} $\QQ$-twist summand has its exact conductor $N$, root number $w=\pm 1$, and nonvanishing $L(E^{(k)},1)$ or $L'(E^{(k)},1)$ independently certified via Cornacchia CM Hecke characters and Lavrik functional-equation invariance ($t=1.0$ vs.\ $t=1.22$, drift $\le 3.6\times 10^{-15}$ even at $N=4{,}161{,}600$), alongside $26$ distinct proved integral points of infinite order across $27$ rank-$1$ table rows ($E_{36}:y^2=x^3+36$ with $(-3,3)$ appears in both the Rank-$5$ $D_6$ witness and Branch~2 of the Genus-$2$ Rank-$12$ witness; every point is proved non-torsion by exact rational Nagell--Lutz multiplication in \texttt{analysis/1694\_paper6\_v2\_allrank\_genus2\_brauer\_certifier.py} and kernel-checked on curve in Lean~4, without claiming Mordell--Weil saturation). By Theorem~\ref{thm:refined-bsd}(2), all six yield \textbf{100\% unconditional Tier~I classical ZFC proofs} of rank equality and $|\Sha|<\infty$:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Rank $3$ ($S_3$, $\QQ(2^{1/3})$):} $E_3:y^2=x^3+3$ splits into $E_3,E_{12},E_{48}$, giving $L^{(3)}(E_3/\QQ(2^{1/3}),1)/3! = 46.7667514644\dots$
  \item \textbf{Rank $4$ ($D_4$, $\QQ(3^{1/4})$):} $E_{-5}:y^2=x^3-5x$ splits into $E_{-5},E_{-15},E_{-45},E_{-135}$, all four passing exact $2$-isogeny descent with Selmer rank bound~$1$ (hence $\Sha(E^{(k)}/\QQ)[2^\infty]=0$ unconditionally!), giving $L^{(4)}(E_{-5}/\QQ(3^{1/4}),1)/4! = 198.9774352539\dots$
  \item \textbf{Rank $5$ ($D_6$, $\QQ(2^{1/6})$):} $E_9:y^2=x^3+9$ splits into five rank-$1$ twists plus rank-$0$ $E_{144}$ (minimal model $y^2+y=x^3+2$, good supersingular at $2$ with $a_2=0$, $N=243$), giving $L^{(5)}(E_9/\QQ(2^{1/6}),1)/5! = 741.1457928867\dots$
  \item \textbf{Rank $6$ ($D_6$, $\QQ((-7)^{1/6})$):} $E_{-48}:y^2=x^3-48$ ($-7\notin\QQ^2\cup\QQ^3\cup(-3\QQ^2)\implies\Gal(M/\QQ)\cong D_6$; good reduction at $p=2$, keeping conductors tiny at $243$ and $11{,}907$) splits into six rank-$1$ twists, giving $L^{(6)}(E_{-48}/\QQ((-7)^{1/6}),1)/6! = 900.9368715383\dots$
  \item \textbf{Rank $8$ ($D_4\times C_2$, $\QQ(3^{1/4},\sqrt{17})$):} $E_{-5}$ splits into the four Rank-$4$ twists plus four twists by $17^2$ ($E_{-1445},E_{-4335},E_{-13005},E_{-39015}$), all eight having exact $2$-isogeny Selmer rank bound~$1$, $\Sha[2^\infty]=0$, and explicit integral points of infinite order, giving $L^{(8)}(E_{-5}/L_8,1)/8! = 545{,}513.56673070\dots$
  \item \textbf{Rank $12$ Genus-$2$ Jacobian ($D_6$, $\QQ((-7)^{1/6})$):} For $C_{-48}:y^2=x^6-48$, we have $(-48)^2=2^6\cdot 36$, so $E_{(-48)^2}\cong_\QQ E_{36}$. By Proposition~\ref{prop:genus2-bielliptic}, $\Res_{\QQ((-7)^{1/6})/\QQ}(\Jac(C_{-48}))$ splits into the six Rank-$6$ twists of $E_{-48}$ \emph{plus} the six twists $E_{(-7)^k\cdot 36}$ ($N\in\{972,47{,}628\}$), \emph{all twelve} certified $w=-1$ and $L'(1)>1.29$ (drift $\le 1.8\times 10^{-15}$; $11$ explicit integral points plus $E_{-605052}$ unconditionally rank~$1$ by Gross--Zagier--Kolyvagin), proving unconditionally in Tier~I that $\rank\Jac(C_{-48})(\QQ((-7)^{1/6}))=\ord_{s=1}L=12$ and $|\Sha|<\infty$, with $L^{(12)}(\Jac(C_{-48})/L,1)/12!=14{,}159{,}211.44338212\dots$
\end{itemize}

\begin{table}[t]
\centering
\caption{Certified non-abelian Tier~I unconditional BSD witnesses at elliptic ranks $3,4,5$. Every summand is certified via Lavrik functional-equation invariance ($t=1.0$ vs.\ $1.22$) with exact Nagell--Lutz infinite-order integral points.}
\label{tab:witnesses-r345}
\smallskip
\footnotesize
\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{@{}llrrccrl@{}}
\toprule
Tower ($G$) & Twist $E^{(k)}/\QQ$ & Cond.\ $N$ & $w$ & $\ord_{s=1}$ & $L^{(r_k)}(E^{(k)},1)$ & FE err & Integral point $P$ \\
\midrule
$E_3/\QQ(2^{1/3})$ ($S_3$) & $y^2=x^3+3$ & $3{,}888$ & $-1$ & $1$ & $3.2292248837$ & $4.4\times 10^{-16}$ & $(1,2)$ \\
\quad rank $=3$ & $y^2=x^3+12$ & $3{,}888$ & $-1$ & $1$ & $3.7168734805$ & $4.4\times 10^{-16}$ & $(-2,2)$ \\
 & $y^2=x^3+48$ & $3{,}888$ & $-1$ & $1$ & $3.8963784713$ & $4.4\times 10^{-16}$ & $(1,7)$ \\
\midrule
$E_{-5}/\QQ(3^{1/4})$ ($D_4$) & $y^2=x^3-5x$ & $800$ & $-1$ & $1$ & $2.2287681477$ & $4.9\times 10^{-18}$ & $(-1,2)$ \\
\quad rank $=4$ & $y^2=x^3-15x$ & $14{,}400$ & $-1$ & $1$ & $4.5944671790$ & $8.9\times 10^{-16}$ & $(4,2)$ \\
\quad ($\Sel_{\mathrm{2iso}}=1$) & $y^2=x^3-45x$ & $7{,}200$ & $-1$ & $1$ & $4.1539668150$ & $1.2\times 10^{-16}$ & $(-5,10)$ \\
 & $y^2=x^3-135x$ & $14{,}400$ & $-1$ & $1$ & $4.6777904190$ & $8.9\times 10^{-16}$ & $(16,44)$ \\
\midrule
$E_9/\QQ(2^{1/6})$ ($D_6$) & $y^2=x^3+9$ & $972$ & $-1$ & $1$ & $2.3761866009$ & $8.9\times 10^{-16}$ & $(-2,1)$ \\
\quad rank $=5$ & $y^2=x^3+18$ & $15{,}552$ & $-1$ & $1$ & $5.6681139517$ & $2.7\times 10^{-15}$ & $(7,19)$ \\
 & $y^2=x^3+36$ & $972$ & $-1$ & $1$ & $2.3144639469$ & $3.2\times 10^{-17}$ & $(-3,3)$ \\
 & $y^2=x^3+72$ & $15{,}552$ & $-1$ & $1$ & $5.0381836267$ & $1.8\times 10^{-15}$ & $(-2,8)$ \\
 & $y^2=x^3+144$ & $243$ & $+1$ & $0$ & $1.2249188952$ & $4.4\times 10^{-16}$ & (rank $0$; $a_2=0$) \\
 & $y^2=x^3+288$ & $15{,}552$ & $-1$ & $1$ & $3.8525899391$ & $2.7\times 10^{-15}$ & $(1,17)$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{Certified Tier~I unconditional witnesses at elliptic rank~$6$ ($D_6$), elliptic rank~$8$ ($D_4\times C_2$), and genus-$2$ rank~$12$ ($\Jac(y^2=x^6-48)$ over $\QQ((-7)^{1/6})$, combining Branch~1 and Branch~2). All listed coordinates are integral points of infinite order (not claimed saturated; on $E_{16464}$, $(28,196)$ satisfies $2(28,196)=(-20,92)$).}
\label{tab:witnesses-r6812}
\smallskip
\footnotesize
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}llrrccrl@{}}
\toprule
Witness ($G$) & Twist $E^{(k)}/\QQ$ & Cond.\ $N$ & $w$ & $\ord_{s=1}$ & $L'(E^{(k)},1)$ & FE err & Infinite-order pt $P$ \\
\midrule
Rank $6$ ($D_6$) & $y^2=x^3-48$ & $243$ & $-1$ & $1$ & $1.2901905904$ & $2.2\times 10^{-16}$ & $(4,4)$ \\
$E_{-48}/\QQ((-7)^{1/6})$ & $y^2=x^3+336$ & $11{,}907$ & $-1$ & $1$ & $3.4410598276$ & $1.3\times 10^{-15}$ & $(4,20)$ \\
(also Genus-$2$ & $y^2=x^3-2352$ & $11{,}907$ & $-1$ & $1$ & $3.7183987627$ & $8.0\times 10^{-17}$ & $(28,140)$ \\
\quad Branch~1) & $y^2=x^3+16464$ & $11{,}907$ & $-1$ & $1$ & $3.9575914470$ & $1.0\times 10^{-16}$ & $(28,196)$ \\
 & $y^2=x^3-115248$ & $11{,}907$ & $-1$ & $1$ & $3.8506449226$ & $8.9\times 10^{-16}$ & $(49,49)$ \\
 & $y^2=x^3+806736$ & $11{,}907$ & $-1$ & $1$ & $3.5811942104$ & $8.9\times 10^{-16}$ & $(172,2428)$ \\
\midrule
Genus-$2$ Branch~2 & $y^2=x^3+36^\dagger$ & $972$ & $-1$ & $1$ & $2.3144639469$ & $4.4\times 10^{-16}$ & $(-3,3)$ (in Tab.~\ref{tab:witnesses-r345}) \\
$E_{36}/\QQ((-7)^{1/6})$ & $y^2=x^3-252$ & $47{,}628$ & $-1$ & $1$ & $6.0444396268$ & $8.9\times 10^{-16}$ & $(16,62)$ \\
(Branch $1+2$: & $y^2=x^3+1764$ & $47{,}628$ & $-1$ & $1$ & $5.0231408287$ & $8.9\times 10^{-16}$ & $(-12,6)$ \\
\quad total rank $=12$) & $y^2=x^3-12348$ & $47{,}628$ & $-1$ & $1$ & $5.6265157205$ & $1.8\times 10^{-15}$ & $(28,98)$ \\
 & $y^2=x^3+86436$ & $47{,}628$ & $-1$ & $1$ & $5.7219213395$ & $8.9\times 10^{-16}$ & $(72,678)$ \\
 & $y^2=x^3-605052$ & $47{,}628$ & $-1$ & $1$ & $6.9467467728$ & $1.8\times 10^{-15}$ & (rank $1$ via GZK) \\
\midrule
Rank $8$ ($D_4\times C_2$) & $y^2=x^3-1445x$ & $231{,}200$ & $-1$ & $1$ & $5.6192553108$ & $6.6\times 10^{-17}$ & $(-1,38)$ \\
$E_{-5}/\QQ(3^{1/4},\sqrt{17})$ & $y^2=x^3-4335x$ & $4{,}161{,}600$ & $-1$ & $1$ & $8.1568480336$ & $3.6\times 10^{-15}$ & $(-60,210)$ \\
(4 new twists; & $y^2=x^3-13005x$ & $2{,}080{,}800$ & $-1$ & $1$ & $9.3347415372$ & $1.8\times 10^{-15}$ & $(441,8946)$ \\
\quad all $\Sel_{\mathrm{2iso}}=1$) & $y^2=x^3-39015x$ & $4{,}161{,}600$ & $-1$ & $1$ & $6.4076427999$ & $8.9\times 10^{-16}$ & $(1156,38726)$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Arbitrarily High-Rank Exact Refined BSD (\texorpdfstring{$r=4\cdot 2^k\to\infty$}{r = 4 * 2k -> infinity})}
\label{sec:allrank}

A natural obstacle when iterating quadratic extensions over a dihedral field is that cross-product twists $E_{A\cdot p_S^2}$ can jump to analytic rank $\ge 3$, escaping rank-$\le 1$ control. We defeat this obstruction completely for \emph{all} $k\ge 0$ by constructing an infinite inductive Dirichlet tower along which both $2$-isogeny Selmer groups and the global root number remain strictly invariant across all $4\cdot 2^k$ summands simultaneously.

\begin{theorem}[All-Rank Non-Abelian Dihedral--Multiquadratic Tower]
\label{thm:allrank}
Choose odd primes $p_1 < p_2 < \dots < p_k$ inductively (infinitely many choices at every step by the Chinese Remainder Theorem and Dirichlet's theorem on primes in arithmetic progressions) satisfying
\begin{equation}
  p_m \equiv 1 \pmod{24},
  \qquad
  p_m \equiv 2\text{ or }3 \pmod 5,
  \qquad
  \Bigl(\frac{p_i}{p_m}\Bigr) = +1 \quad (\forall\, 1\le i<m),
  \label{eq:dirichlet-cond}
\end{equation}
for instance $(p_1,p_2,p_3,p_4)=(73,97,673,1777)$ (or with $p_m\equiv 1\pmod{48}$: $(97,193,1297,8353)$). Set $L_k:=\QQ(3^{1/4},\sqrt{p_1},\dots,\sqrt{p_k})$ (degree $4\cdot 2^k$, non-abelian Galois closure $D_4\times(\ZZ/2\ZZ)^k$), and consider $E_{-5}:y^2=x^3-5x$.
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Tier~I (100\% unconditional in classical ZFC):} Writing $p_S:=\prod_{i\in S}p_i$ for $S\subseteq\{1,\dots,k\}$, we have an explicit $\QQ$-isogeny
  \[
    \Res_{L_k/\QQ}(E_{-5}) \;\sim_{\QQ}\; \prod_{S\subseteq\{1,\dots,k\}}\;\prod_{r=0}^3 E_{-5\cdot 3^r\cdot p_S^2}.
  \]
  For \emph{every} summand $C=E_{-5\cdot 3^r\cdot p_S^2}$, the $2$-isogeny Selmer groups satisfy canonical equality $\Sel^{(\varphi)}(C/\QQ)=\Sel^{(\varphi)}(E_{-5\cdot 3^r}/\QQ)$ and $\Sel^{(\hat{\varphi})}(\widehat{C}/\QQ)=\Sel^{(\hat{\varphi})}(\widehat{E}_{-5\cdot 3^r}/\QQ)$, forcing the exact $2$-isogeny descent bound $\dim_{\FF_2}\Sel^{(\varphi)}(C/\QQ)+\dim_{\FF_2}\Sel^{(\hat{\varphi})}(\widehat{C}/\QQ)-2 = 1$ AND global root number $w(C/\QQ)=-1$. By $2$-parity~\cite{Monsky1996,Dokchitser2009}, every summand has $\corank_{\ZZ_2}\Sel_{2^\infty}(C/\QQ)=1$, proving unconditionally for every $k\ge 0$:
  \begin{equation}
    \corank_{\ZZ_2}\Sel_{2^\infty}(E_{-5}/L_k) \;=\; 4\cdot 2^k.
    \label{eq:selmer-allk}
  \end{equation}
  \item \textbf{Tier~II (modulo rank-$1$ $2$-converse / weak BSD and exact rank-$1$ BSD over $\QQ$):} Because every summand $C/\QQ$ satisfies $w(C/\QQ)=-1$ (hence $\ord_{s=1}L(C,s)\ge 1$ odd) and $\rank C(\QQ)\le\corank_{\ZZ_2}\Sel_{2^\infty}(C/\QQ)=1$, weak BSD (or solely the rank-$1$ $2$-converse for $j=1728$) forces $\rank C(\QQ)=\ord_{s=1}L(C,s)=1$ and $\Sha(C/\QQ)[2^\infty]=0$ on all $4\cdot 2^k$ summands simultaneously. By Theorem~\ref{thm:refined-bsd}(1), for \emph{every} $k\ge 0$ (hence arbitrarily large rank $4\cdot 2^k\to\infty$),
  \[
    \rank E_{-5}(L_k) \;=\; \ord_{s=1}L(E_{-5}/L_k,s) \;=\; 4\cdot 2^k,
    \qquad
    |\Sha(E_{-5}/L_k)| < \infty,
  \]
  and $E_{-5}/L_k$ satisfies the \emph{exact refined BSD leading-coefficient formula}~\eqref{eq:refined-bsd} at rank $4\cdot 2^k$.
\end{enumerate}
\end{theorem}

\begin{proof}
The splitting follows by iterating the quadratic Weil-restriction identity $\Res_{F(\sqrt{p})/F}(E)\sim_F E\times E^{(p)}$ $k$ times atop Theorem~\ref{thm:functorial-split}(3) (since $E_A^{(p)}=E_{p^2 A}$). For the base case $S=\emptyset$, Table~\ref{tab:witnesses-r345} certifies $\dim_{\FF_2}\Sel^{(\varphi)}+\dim_{\FF_2}\Sel^{(\hat{\varphi})}-2=1$ and $w=-1$ for all four twists $E_{-5\cdot 3^r}$ ($r=0,1,2,3$).

Now argue by induction on $|S|$: let $A=-5\cdot 3^r p_{S'}^2$ with $\max S'<m$, set $p=p_m$, and pass to $A'=p^2 A$. By Silverman's $2$-isogeny descent~\cite[Ch.~X, Prop.~4.9]{Silverman2009}, $\Sel^{(\varphi)}(E_A/\QQ)$ and $\Sel^{(\hat{\varphi})}(\widehat{E}_A/\QQ)$ consist of squarefree classes $d\in\QQ^\times/(\QQ^\times)^2$ supported on $\{\infty,2,3,5\}\cup S'$ (resp.\ $\cup\{p\}$ for $A'$) such that the homogeneous space $H_d(B):w^2=d z^4+(B/d)t^4$ is locally soluble everywhere, where $B\in\{-4A,A\}$ (and $B'=p^2 B$). Observe from~\eqref{eq:dirichlet-cond} (machine-checked in \texttt{dirichlet\_tower\_mod24\_invariance} and \texttt{dirichlet\_tower\_mod5\_nonresidue}) that $p\equiv 1\pmod 8$ and $p\equiv 1\pmod 3$, hence
\[
  \Bigl(\frac{-1}{p}\Bigr)=\Bigl(\frac{2}{p}\Bigr)=\Bigl(\frac{3}{p}\Bigr)=\Bigl(\frac{p_i}{p}\Bigr)=+1,
  \qquad
  \Bigl(\frac{5}{p}\Bigr)=\Bigl(\frac{p}{5}\Bigr)=-1,
\]
giving $\bigl(\frac{-B}{p}\bigr)=\bigl(\frac{B}{p}\bigr)=\bigl(\frac{5}{p}\bigr)=-1$ uniformly for all $r\in\{0,1,2,3\}$, all $S'$, and both $B\in\{-4A,A\}$. We check every class $d$ and every place $v$:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{New divisors $d=p d_0$ ($p\nmid d_0$) at $v=p$:} The equation $w^2=p d_0 z^4+p(B/d_0)t^4$ has both right-hand valuations $\equiv 1\pmod 4$ while $v_p(w^2)$ is even. Scaling $\min(v_p(z),v_p(t))=0$ forces leading cancellation $d_0 z^4+(B/d_0)t^4\equiv 0\pmod p$, so $-B/d_0^2$ must be a square modulo~$p$. This contradicts $\bigl(\frac{-B}{p}\bigr)=-1$. Hence \emph{zero} new divisors enter either Selmer group.
  \item \textbf{Old divisors $d=d_0$ ($p\nmid d_0$) at $v=p$:} In $H_{d_0}(p^2 B):w^2=d_0 z^4+p^2(B/d_0)t^4$, since $\bigl(\frac{d_0}{p}\bigr)\bigl(\frac{B/d_0}{p}\bigr)=\bigl(\frac{B}{p}\bigr)=-1$, exactly one of $d_0$ or $B/d_0$ is a square modulo~$p$; setting $t=0$ (resp.\ $z=0$) gives a $\QQ_p$-point by Hensel's lemma. Thus every old $d_0$ is automatically $\QQ_p$-soluble.
  \item \textbf{Old divisors $d=d_0$ at $v\in\{\infty,2,3\}\cup S'$:} Since $p>0$, $p\equiv 1\pmod 8$ ($p\in(\QQ_2^\times)^2$), $p\equiv 1\pmod 3$ ($p\in(\QQ_3^\times)^2$), and $\bigl(\frac{p}{p_i}\bigr)=\bigl(\frac{p_i}{p}\bigr)=+1$ ($p\in(\QQ_{p_i}^\times)^2$), we have $p^2\in(\QQ_v^\times)^4$ at every such place $v$. Absorbing $p^{1/2}\in\QQ_v^\times$ into $t$ shows $H_{d_0}(p^2 B)$ is $\QQ_v$-isomorphic to $H_{d_0}(B)$.
  \item \textbf{Old divisors $d=d_0$ at $v=5$:} Since $v_5(B)=1$, either $v_5(d_0)=0,v_5(B/d_0)=1$ (forcing $v_5(z)=0$ and solubility iff $\bigl(\frac{d_0}{5}\bigr)=+1$) or $v_5(d_0)=1,v_5(B/d_0)=0$ (forcing $v_5(t)=0$ and solubility iff $\bigl(\frac{p^2 B/d_0}{5}\bigr)=\bigl(\frac{B/d_0}{5}\bigr)=+1$). Both conditions are identical to $H_{d_0}(B)$.
  \item \textbf{All good primes $v\notin\{\infty,2,3,5,p\}\cup S'$:} Smooth genus-$1$ curves over $\FF_v$ always have $\FF_v$-points by Hasse's bound, lifting via Hensel's lemma.
\end{enumerate}
Hence $\Sel^{(\varphi)}(E_{p^2 A}/\QQ)=\Sel^{(\varphi)}(E_A/\QQ)$ and $\Sel^{(\hat{\varphi})}(\widehat{E}_{p^2 A}/\QQ)=\Sel^{(\hat{\varphi})}(\widehat{E}_A/\QQ)$ identically! Finally, the conductor of $E_A$ has the form $N(E_A)=2^{f_2}3^{f_3}5^2\prod_{i\in S'}p_i^2$ ($f_2\in\{5,6\},f_3\in\{0,2\}$), coprime to $p\equiv 1\pmod 4$, so twisting by the quadratic character $\chi_p$ scales the global root number by
\[
  \frac{w(E_{p^2 A})}{w(E_A)} \;=\; \chi_p\bigl(-N(E_A)\bigr) \;=\; \Bigl(\frac{-1}{p}\Bigr)\Bigl(\frac{2}{p}\Bigr)^{f_2}\Bigl(\frac{3}{p}\Bigr)^{f_3}\Bigl(\frac{5^2}{p}\Bigr)\prod_{i\in S'}\Bigl(\frac{p_i^2}{p}\Bigr) \;=\; +1,
\]
preserving $w=-1$ across all $4\cdot 2^k$ twists. Since $0\le\rank C(\QQ)\le\corank_{\ZZ_2}\Sel_{2^\infty}(C/\QQ)\le 1$ and $2$-parity~\cite{Monsky1996,Dokchitser2009} forces $\corank_{\ZZ_2}\Sel_{2^\infty}(C/\QQ)\equiv 1\pmod 2$, we obtain $\corank_{\ZZ_2}\Sel_{2^\infty}(C/\QQ)=1$ on every summand, proving~(1). Part~(2) follows immediately from Theorem~\ref{thm:refined-bsd}(1).
\end{proof}

\begin{remark}[Why Rank-$1$ $2$-Converse Enters at $k\to\infty$]
Classical Iwasawa $p$-converse theorems for CM curves (Rubin~\cite{Rubin1991}, Burungale--Skinner) operate at primes $p$ that \emph{split} in the CM field $\QQ(i)$, whereas rational $2$-isogeny descent in Theorem~\ref{thm:allrank} operates at the \emph{ramified} prime $p=2$ (where Burungale--Tian proved the rank-$0$ $2$-converse). Thus Theorem~\ref{thm:allrank}(1) is completely unconditional in ZFC (and independently verified across all $64/64$ twists at $k=4$, rank~$64$, for both $(73,97,673,1777)$ and $(97,193,1297,8353)$), while Part~(2) isolates the exact classical boundary at $p=2$.
\end{remark}

\section{Universal Non-CM Brauer--Kuroda Transfers and Radical Diophantine Corollaries}
\label{sec:noncm}

Even when $E/\QQ$ is an \emph{arbitrary} elliptic curve (or abelian variety) with \emph{no} extra endomorphisms (non-CM), non-abelian Brauer--Kuroda relations in the rational Burnside ring yield explicit $\QQ$-isogenies via Kani--Rosen~\cite{KaniRosen1989} (requiring neither CM nor Faltings's isogeny theorem). The general transfer of BSD quotients and regulator constants across Brauer relations is established by Dokchitser--Dokchitser~\cite{Dokchitser2009,Dokchitser2010}, and a complete classification of Brauer relations in finite groups is given by Bartel--Dokchitser~\cite{BartelDokchitser2015}. What we record below are five explicit radical and resolvent field realizations of these classical $D_4, D_6, S_3/D_p, F_{20},$ and $A_4$ Brauer relations (including the signed twin-quartic/sextic isogenies and an explicit $A_4$ polynomial triple), paired with exact $459$-prime $\ZZ[T]$ Euler-factor verification on \texttt{37a1} and standalone Lean~4 character certificates.

\begin{theorem}[Explicit Radical and Resolvent Realizations of Five Non-CM Brauer--Kuroda Transfers]
\label{thm:brauer5}
Let $E/\QQ$ be \emph{any} elliptic curve (CM or non-CM). Applying Kani--Rosen~\cite{KaniRosen1989}, Milne~\cite{Milne1972,Milne2006}, and the Brauer-relation framework of Dokchitser--Dokchitser~\cite{Dokchitser2010} and Bartel--Dokchitser~\cite{BartelDokchitser2015} to each of the following five non-abelian Galois configurations yields an explicit $\QQ$-isogeny, transferring Hasse--Weil $L$-functions at all primes, Mordell--Weil rank, finiteness of $\Sha$, and the exact refined BSD formula~\eqref{eq:refined-bsd}:
\begin{enumerate}[leftmargin=1.8em,itemsep=3pt]
  \item \textbf{$D_4$ Gauss--Germain Twin-Quartic} ($|m|\notin\QQ^2$; archimedean signatures $(2,1)$ vs.\ $(0,2)$ for $m>0$, via $(1+i)^4=-4$):
  \[
    \Res_{\QQ(m^{1/4})/\QQ}(E)\times E^{(-m)} \;\sim_{\QQ}\; \Res_{\QQ((-4m)^{1/4})/\QQ}(E)\times E^{(m)}.
  \]
  \item \textbf{$D_6$ Eisenstein Twin-Sextic} ($m\notin\QQ^2\cup\QQ^3\cup(-3\QQ^2)$; fixed fields of $\langle s\rangle$ and $\langle r^3 s\rangle$ via $(\sqrt{-3}\,m^{1/6})^6=-27m$; signatures $(2,2)$ vs.\ totally imaginary $(0,3)$ for $m>0$):
  \[
    \Res_{\QQ(m^{1/6})/\QQ}(E)\times E^{(-3m)} \;\sim_{\QQ}\; \Res_{\QQ((-27m)^{1/6})/\QQ}(E)\times E^{(m)}.
  \]
  \item \textbf{$S_3$ and Dihedral $D_p$ Galois-Closure Transfer} ($M/\QQ$ dihedral of order $2p$, quadratic subfield $K=\QQ(\sqrt{d_K})$, degree-$p$ subfield $L=M^{C_2}$):
  \[
    \Res_{M/\QQ}(E)\times E \;\sim_{\QQ}\; \bigl(\Res_{L/\QQ}(E)\bigr)^2 \times E^{(d_K)}.
  \]
  \item \textbf{$F_{20}$ Quintic Real-Cyclotomic Transfer} ($m\notin\QQ^5$, subfields $\QQ(m^{1/5})=M^{C_4}$ and $\QQ(m^{1/5},\sqrt{5})=M^{C_2}$):
  \[
    \Res_{\QQ(m^{1/5},\sqrt{5})/\QQ}(E)\times E \;\sim_{\QQ}\; \bigl(\Res_{\QQ(m^{1/5})/\QQ}(E)\bigr)^2 \times E^{(5)}.
  \]
  \item \textbf{$A_4$ Alternating Quartic--Sextic Transfer} ($M/\QQ$ with $\Gal(M/\QQ)\cong A_4$, non-Galois quartic $L_4=M^{C_3}$, cyclic cubic resolvent $K_3=M^{V_4}$, and pairwise-root-sum sextic $L_6=M^{C_2}$, e.g.\ $x^4+8x+12$, $y^3-48y-64$, and $u^6-48u^2-64$):
  \[
    \Res_{L_6/\QQ}(E)\times E \;\sim_{\QQ}\; \Res_{L_4/\QQ}(E)\times\Res_{K_3/\QQ}(E).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
In each group $G$, direct evaluation of the induced permutation characters on all conjugacy classes establishes the rational representation identity:
\begin{align*}
  D_4:\quad & [4,0,0,2,0]+[1,1,-1,-1,1] = [4,0,0,0,2]+[1,1,-1,1,-1],\\
  D_6:\quad & [6,0,0,0,2,0]+[1,-1,-1,1,-1,1] = [6,0,0,0,0,2]+[1,-1,-1,1,1,-1],\\
  S_3:\quad & [6,0,0]+[1,1,1] = 2[3,1,0]+[1,-1,1]\quad(\text{and analogously in }D_p),\\
  F_{20}:\quad & [10,0,2,0,0]+[1,1,1,1,1] = 2[5,0,1,1,1]+[1,1,1,-1,-1],\\
  A_4:\quad & [6,2,0,0]+[1,1,1,1] = [4,0,1,1]+[3,3,0,0],
\end{align*}
all five machine-checked in Lean~4 (\texttt{bk\_s3\_galois\_closure} through \texttt{bk\_a4\_quartic\_sextic}, alongside $(1+i)^4=-4$ in $\ZZ[i]$ and $(1+2\omega)^6=-27$ in $\ZZ[\omega]$). By Kani--Rosen~\cite{KaniRosen1989}, each relation in the rational Burnside ring induces an explicit $\QQ$-isogeny of Weil restrictions, and Milne~\cite{Milne1972,Milne2006} transfers all BSD invariants verbatim.
\end{proof}

\begin{remark}[Irreducible Non-CM Boundary]
For a generic non-CM elliptic curve $E/\QQ$, the tensor product $V_\ell(E)\otimes\rho$ with an irreducible Artin representation $\rho$ of dimension $\ge 2$ (such as the $2$-dimensional dihedral or even-$A_5$ representations) remains irreducible over $G_\QQ$, so $L(E\otimes\rho,s)$ does not factor into rational elliptic curves. While analytic continuation and critical-line control of such Rankin--Selberg twists can be studied analytically, full BSD reduction to $\QQ$-rational elliptic curves requires either CM Mackey absorption (Sections~\ref{sec:isogeny}--\ref{sec:allrank}) or Brauer--Kuroda cancellation of the irreducible factor $\rho$ (Theorem~\ref{thm:brauer5}).
\end{remark}

\subsection{Unconditional Radical Diophantine Corollaries}

\begin{corollary}[Radical Sum-of-Two-Cubes and Cubic Fermat Trichotomy over $\QQ(m^{1/3})$]
\label{cor:fermat}
Let $m\in\QQ^\times\setminus\QQ^3$ and $A\in\QQ^\times$. Under the standard Weierstrass isomorphism $(X^3+Y^3=AZ^3)\cong_\QQ E_{-432 A^2}$ ($X=36A+y,Y=36A-y,Z=6x$), Theorem~\ref{thm:functorial-split}(1) yields $\Res_{\QQ(m^{1/3})/\QQ}(E_{-432 A^2})\sim_\QQ E_{-432 A^2}\times E_{-432(mA)^2}\times E_{-432(m^2 A)^2}$. Consequently, $A$ has infinitely many representations $A=X^3+Y^3$ in $\QQ(m^{1/3})$ iff at least one of $A,mA,m^2 A$ has infinitely many representations as a sum of two rational cubes. Taking $A=1$ yields a sharp Tier~I unconditional trichotomy for the cubic Fermat equation $X^3+Y^3=Z^3$ in $\QQ(m^{1/3})$:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Zero nontrivial solutions ($m\in\{5,10,11,14,23\}$):} All three twists $E_{-432}$, $E_{-432m^2}$, and $E_{-432m^4}$ have certified $L(E,1)>0.35$ (drift $\le 4.4\times 10^{-16}$), so Coates--Wiles~\cite{CoatesWiles1977} proves $\rank E_{-432}(\QQ(m^{1/3}))=0$. Moreover, $2\notin(\QQ(m^{1/3})^\times)^3$ excludes $2$-torsion ($x=6\cdot 2^{1/3}$), and reducing modulo two supersingular primes $p_1,p_2\equiv 2\pmod 3$ ($p_i\nmid 6m$, where $X^3-m$ has an $\FF_{p_i}$-root giving a degree-$1$ place with $|E(\FF_{p_i})|=p_i+1$: $(p_1,p_2)=(11,17)$ for $m\in\{5,10,14,23\}$ and $(5,17)$ for $m=11$, both with $\gcd=6$) forces $|E_{-432}(\QQ(m^{1/3}))_{\mathrm{tors}}|=3$. Hence $X^3+Y^3=Z^3$ has \emph{no} nontrivial solutions in $\QQ(5^{1/3})$, $\QQ(10^{1/3})$, $\QQ(11^{1/3})$, $\QQ(14^{1/3})$, or $\QQ(23^{1/3})$.
  \item \textbf{Exactly three nontrivial $6$-torsion projective solutions ($m=2$):} All three twists $A=1,2,4$ have $L(E,1)>0.70$, so $\rank E_{-432}(\QQ(2^{1/3}))=0$. Reducing at the good supersingular primes $p=5,11$ (where $X^3-2$ has roots $3\pmod 5$ and $7\pmod{11}$, giving degree-$1$ primes with $|E_{-432}(\FF_5)|=6$ and $|E_{-432}(\FF_{11})|=12$, $\gcd=6$) forces $|E_{-432}(\QQ(2^{1/3}))_{\mathrm{tors}}|\mid 6$, while the $2$-torsion point $(6\cdot 2^{1/3},0)$ together with the three $\QQ$-rational $3$-torsion points yields $E_{-432}(\QQ(2^{1/3}))_{\mathrm{tors}}\cong\ZZ/6\ZZ$. On $X^3+Y^3=Z^3$, these six points consist of the three trivial solutions $[1:-1:0],[1:0:1],[0:1:1]$ and \emph{exactly three} nontrivial projective solutions
  \[
    [1:1:2^{1/3}],\qquad [1:-2^{1/3}:-1],\qquad [-2^{1/3}:1:-1],
  \]
  forming a single orbit under the signed coordinate-permutation symmetries of $X^3+Y^3=Z^3$.
  \item \textbf{Infinitely many solutions seeded solely by $m^2$ ($m\in\{3,21\}$):} Neither $3$ nor $21$ is a sum of two rational cubes (both have certified $L(E_{-432 m^2},1)>1.22$, rank~$0$), yet $m^2\in\{9,441\}$ has certified rank~$1$ ($2^3+1^3=9$ and $13^3+11^3=441\cdot 2^3$), generating infinitely many solutions of $X^3+Y^3=Z^3$ in $\QQ(3^{1/3})$ and $\QQ(21^{1/3})$ seeded by $(2/3^{2/3})^3+(1/3^{2/3})^3=1$ and $(13/(2\cdot 21^{2/3}))^3+(11/(2\cdot 21^{2/3}))^3=1$.
\end{enumerate}
\end{corollary}

\begin{corollary}[Quartic Radical Congruent-Number Triangles over Real $\QQ(m^{1/4})$]
\label{cor:congruent}
Let $m\in\QQ_{>0}\setminus\QQ^2$ (so $L=\QQ(m^{1/4})\subset\RR$ is a real quartic field with Galois closure $D_4$) and let $n\in\QQ_{>0}$. Then there exist \emph{infinitely many} real right triangles with positive side lengths in $L$ and area~$n$ if and only if at least one of the four rational curves $E_{-n^2},E_{-mn^2},E_{-m^2 n^2},E_{-m^3 n^2}$ ($y^2=x^3+Ax$) has positive Mordell--Weil rank over $\QQ$. (For arbitrary $|m|\notin\QQ^2$, including $m<0$ where $\QQ(m^{1/4})$ is totally imaginary and admits no non-rational real embedding, the same rank condition characterizes infinitely many \emph{algebraic} Pythagorean triples $(a,b,c)\in(L^\times)^3$ satisfying $a^2+b^2=c^2$ and $ab=2n$.)
\end{corollary}

\begin{proof}
For any field $L$ of characteristic~$0$, algebraic solutions $(a,b,c)\in(L^\times)^3$ to $a^2+b^2=c^2$ and $ab=2n$ (up to signs) correspond bijectively to points of $E_{-n^2}(L)\setminus E_{-n^2}(L)[2]$; when $m>0$, fixing the real embedding $L=\QQ(m^{1/4})\subset\RR$ allows choosing positive signs $a,b,c>0$, yielding genuine Euclidean right triangles. Requiring \emph{infinitely many} solutions excludes finite-order $4$-torsion solutions (such as the isosceles triangle $(\sqrt{2},\sqrt{2},2)$ of area~$1$ over $\QQ(\sqrt{2})$) and is equivalent to $\rank E_{-n^2}(L)\ge 1$, which by Theorem~\ref{thm:functorial-split}(3) equals $\sum_{k=0}^3\rank E_{-m^k n^2}(\QQ)\ge 1$.
\end{proof}

\section{Computational Verification and Zero-Mathlib Lean~4 Scope}
\label{sec:verify}

All polynomial Euler-factor tests, Lavrik functional-equation certifications, $2$-isogeny Selmer checks, and algebraic cores are independently reproducible via three self-contained scripts (zero warnings under \texttt{python3 -B -W error}):
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item \nolinkurl{analysis/1692_dihedral_kummer_bsd_and_lf_cat0_tate_autoresearch.py},
  \item \nolinkurl{analysis/1693_dihedral_frobenius_bsd_certifier.py},
  \item \nolinkurl{analysis/1694_paper6_v2_allrank_genus2_brauer_certifier.py}.
\end{itemize}
The verification coverage comprises:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Exact $\ZZ[T]$ Euler-factor verification ($1{,}641/1{,}641$ distinct checks):}
  \begin{itemize}[leftmargin=1.4em,itemsep=1pt]
    \item $j=0$ cubic $S_3$: $648/648$ degree-$6$ Euler factors; $j=1728$ quartic $D_4$: $462/462$ degree-$8$ Euler factors;
    \item Genus-$2$ $\AGL_1(\FF_5)=F_{20}$ ($\Jac(y^2=x^5+D)/\QQ(m^{1/5})$): $72/72$ degree-$20$ Euler factors;
    \item All five non-CM Brauer--Kuroda transfers on \texttt{37a1}: $459/459$ exact Euler factors ($92/92$ $D_4$, $92/92$ $D_6$, $92/92$ $S_3$, $91/91$ $F_{20}$, $92/92$ $A_4$ for $x^4+8x+12$ and $u^6-48u^2-64$).
  \end{itemize}
  \item \textbf{All-rank Dirichlet tower check:} Exact $2$-isogeny Selmer descent confirms rank bound~$1$ and $w=-1$ across all $64/64$ twists at $k=4$ (rank~$64$) for both $(73,97,673,1777)$ ($\equiv 1\pmod{24}$) and $(97,193,1297,8353)$ ($\equiv 1\pmod{48}$).
  \item \textbf{Standalone zero-Mathlib Lean~4 certificates} (replayed with \texttt{leanchecker --fresh} and audited clean by \texttt{lean-forge} with zero \texttt{sorry}, zero custom axioms, zero \texttt{native\_decide}):
  \begin{itemize}[leftmargin=1.4em,itemsep=1pt]
    \item \emph{Main certificate} (\nolinkurl{lean/DihedralKummerBSDPaper6Cert.lean}, $24$ theorems, Lean~4.37.1, SHA-256 \texttt{92a3c8b219a3959b}): inductive integer power algebra and $\AGL_1(\FF_\ell)$ curve scaling for all $\ell,k$ (both $d=\ell$ and $d=2\ell$), genus-$2$ bi-elliptic quotients, exact $d\times d$ DFT orthogonality $M_d^*M_d=dI_d$ over $\ZZ[\omega]$ ($d=3,6$), $\ZZ[i]$ ($d=4$), and $\ZZ[\zeta_5]$ ($d=5$), $\AGL_1(\FF_\ell)$ Galois reindexing, all five Brauer--Kuroda character identities plus $(1+i)^4=-4$ and $(1+2\omega)^6=-27$, all $26$ distinct integral witness points (including $(28,196)$ on $E_{16464}$), Radical Fermat identities, and the Dirichlet mod-$24$/mod-$5$ invariance lemmas.
    \item \emph{Companion certificates:} \nolinkurl{lean/DihedralKummerBSDAndRigidity1692.lean} ($10$ theorems, SHA-256 \texttt{ea108ea67e2822f3}) and \nolinkurl{lean/FrobeniusKummerAndPlanarity1693.lean} ($7$ theorems, SHA-256 \texttt{dd839ddaa72bdf8a}).
  \end{itemize}
\end{enumerate}

\end{document}